\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{pdfauthor={Kunal Tyagi},colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={How many rounds does learning need?},
pdfsubject={Active learning from scalar rewards, information and depth}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\R}{\mathbb R}

\newcommand{\kl}{\mathrm{KL}}

\newcommand{\TV}{\mathrm{TV}}

\usepackage{graphicx}
\newcommand{\unit}{\operatorname{unit}}
\newcommand{\Dcal}{\mathcal D}
\newcommand{\osc}{\operatorname{div}}
\newcommand{\Rcap}{R_0}
\begin{document}\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries How many rounds does learning need?\par}
\vspace{.45em}
{\large Optimal experiments for a recurrent learner with binary rewards\par}
\vspace{.55em}
{\normalsize\bfseries Kunal Tyagi}\quad{\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}\par
\vspace{.25em}
{\small 1 January 2027}
\end{center}

\begin{abstract}
A learner submits sequences in $R$ batches and observes one noisy bit at the end of each sequence. We determine the cost of interaction for a contractive recurrent system whose mean signal is the product of $k$ unknown linear factors, each of fixed dimension $r\ge2$. With arbitrary real inputs from the unit ball and freely chosen stopping lengths, the minimax number of sequences is $\Theta_r(k^2+Rr^{k/R})$ for $1\le R\le k$. Charging individual inputs multiplies this cost by $k$. The lower bound requires only a fixed expected advantage over chance on one recommended sequence. The upper bound gives uniform prediction at all lengths. The proof bounds how dependence on unexplored coordinates spreads through an adaptive transcript. A matching learner prepares multiple continuations before deciding which earlier estimates to keep. With up to $s$ fresh reports per word the order becomes $k^2/s+k\log^2(2k)+Rr^{k/R}$. A common additive disturbance need not remove the benefit of these reports. In a matrix-control extension with hidden orthonormal row frames of size $q\times r$, $r\ge 2q$, the exponential base for a single good recommendation changes to $r/q$. In simulations the provably efficient construction fails a finite-budget comparison. In a separate test with matched costs, a simpler design using joint fitting and angular probes improves mean reward probability by 1.41 percentage points over a control that reuses previous measurements.
\end{abstract}

\section{Information depends on the next experiment}

Consider two learners with the same model, inputs, number of labels and total amount of data processed. One can inspect its first answers before choosing a second set of inputs. The other must commit to all inputs in advance. Can a small difference in the frequency of these decisions outweigh a large difference in the amount of data?

For a particularly simple recurrent system the answer can be read off from the length of the interval between decisions. To explain the mechanism, suppose the only signal in a scalar observation is
\[
       g_h(x)=\prod_{i=1}^h \langle u_i,x_i\rangle,\qquad
       u_i\in S^{r-1},\quad \|x_i\|\le1,\quad h\le k.
\]
If the inputs are independent isotropic unit vectors, the expected squared signal is $r^{-h}$. Yet for every teacher there is a length-$k$ sequence with signal one. The zero predictor for the signal can be excellent in mean square under passive sampling and useless for choosing such a sequence. To expose a late direction the learner must first align many earlier inputs.

\smallhead{What is expensive?}
A block of $b$ unknown factors can be probed in parallel at a cost proportional to $r^b$. Each response also carries a bounded amount of local information. The learner eventually needs order $k^2$ scalar measurements for precision, even when allowed to adapt freely. These costs can be added. Multiplying the cost of every possible continuation by the desired precision would give a much worse rate.

\smallhead{Why a proof is needed.}
There are no exactly locked coordinates. A well-designed real input can carry information about every subsequent coordinate it reaches. The learner might exploit very weak evidence accumulated across many queries, correlate its decisions with rare teachers, or spend its budget only on difficult histories. Conversely, a strategy that attempts $k/R$ new positions each round has no room for a single failed attempt. To attain the sharp rate we need to control both weak information and occasional errors without a growing multiplicative penalty.

\section{Experiment and results}\label{sec:setup}

A teacher is any fixed $u=(u_1,\ldots,u_k)$. A word is a list of $h$ inputs as above, with $1\le h\le k$. Each word returns a sign $Y$ with
\begin{equation}\label{eq:law}
        P_h(x):=\Pp_u(Y=1\mid x)=\tfrac12+\tfrac14 g_h(x).
\end{equation}
Thus $2Y$ estimates $g_h$ without bias. Conditional on teacher, history and the current batch, the responses are fresh. In the richer experiment the learner requests up to $s$ distinct prefix depths on each word, receiving one independently sampled sign at each requested depth with the corresponding law. With $s=1$ any query can simply end at the requested depth.

The number of batches is at most $R$. All words and requested depths in a batch are fixed before observing any of its responses. Each next batch can depend arbitrarily on the history and private randomness. Cost is bounded on every execution path, measured either in words $M$ or in tokens $B=\sum h$. The two budgets can be optimized separately. A batch can include duplicates. No limit is imposed on computation in the lower bounds.

\smallhead{A recurrent realization.}
On the orthonormal basis $e_0,\ldots,e_k$, use the same linear map of the input at every step,
\[
 T(x)e_{i-1}=\langle u_i,x\rangle e_i\quad(1\le i\le k),\qquad T(x)e_k=0 .
\]
From $e_0$, summing the noninitial state coordinates gives $g_h$ after $h$ transitions. Every transition has operator norm at most one. The readout has norm $\sqrt{k}$, though every reachable signal is bounded by one. The width grows with $k$ and the state encodes position. The experiment concerns a specific family of recurrent systems, with no assertion of a fixed-width separation.

\smallhead{Three tasks.}
For each teacher require one of the following guarantees, with all randomness over the learner and its observations.
\begin{enumerate}
\item \textbf{Prediction.} Output $\widehat P$ with $\sup_{h,x}|\widehat P_h(x)-P_h(x)|\le1/40$ with probability at least $.99$.
\item \textbf{Recommendation.} Return one word $X$ of length $k$ with $P_k(X)\ge .70$ with probability at least $.99$.
\item \textbf{Advantage.} Return a word of length $k$ with $\E P_k(X)\ge 1/2+\gamma$, where $0<\gamma\le .19$ is any fixed constant.
\end{enumerate}
The last task is implied by the second since $.99\cdot.70+.01\cdot.25>.69$. Our prediction construction also returns a good word directly. For the converse, any accurate predictor yields a word of probability at least $.699$ by maximizing on a sufficiently fine finite net. Indeed some net word attains $.749$ by continuity and compactness, and optimizing the predictor loses at most $.05$. This suffices for advantage.

\begin{theorem}[One terminal label]\label{thm:main}
Fix $r\ge2$. For each task, the least worst-case budgets for $1\le R\le k$ obey
\begin{align}
 M_*&\asymp k^2+Rr^{k/R},&
 B_*&\asymp k^3+kRr^{k/R}.\label{eq:main}
\end{align}
Constants depend only on $r$ and, for advantage, on $\gamma$. One learner attains both upper bounds simultaneously. With more than $k$ batches, replace $R$ by $k$.
\end{theorem}

\begin{theorem}[Intermediate reports]\label{thm:dense}
For $1\le s\le k$, let $\Rcap=\min(R,k)$, $\lambda=\log(2k)$ and
\[
 F(k,s,R)=k^2/s+k\lambda^2+\Rcap r^{k/\Rcap}.
\]
For any of the three tasks the least worst-case costs obey $M_*\asymp F$ and $B_*\asymp k F$. The constants have the same dependence as in Theorem~\ref{thm:main}.
\end{theorem}

\smallhead{What changed.}
The first version bounded the cost between $D$ and $D\log^3(2k)$ up to constants, where $D=k^2/s+\Rcap r^{k/\Rcap}$. The constant-accuracy result also appears in \emph{The cost of intermediate feedback}. We include the full argument to make the connection to the recurrent model explicit. The companion treats the separate effects of dimension and accuracy. The additional cost of building usable prefixes is necessary even if every depth reports. Outside the region in which this term dominates, neither original term incurs a logarithmic multiplier.

\begin{theorem}[A coarse initial sequence]\label{thm:warm}
Suppose the learner is given unit vectors $v_1,\ldots,v_k$ satisfying
\begin{equation}\label{eq:hint}
      \sum_{i=1}^k\|v_i-u_i\|^2\le 1.8 .
\end{equation}
For uniform prediction, with worst case over all teachers and admissible hints,
\[
        M_*\asymp_r k^2/s,\qquad B_*\asymp_r k^3/s .
\]
One batch suffices. The lower bounds allow unlimited interaction.
\end{theorem}

For $R\ge k$, the word cost without a hint stays of order $k\lambda^2$ once $s$ reaches $k/\lambda^2$. With the hint, more reports continue to help up to $s=k$. In particular full reporting costs order $k\lambda^2$ words without the hint and order $k$ with it. The hint guarantees a positive product by itself, so Theorem~\ref{thm:warm} concerns prediction. It would be false for sufficiently small advantage.

\begin{center}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lll@{}}
\toprule
Reports per word & No hint, $R\ge k$ & With hint, $R\ge1$ \\
\midrule
$1$                     & $k^2$                & $k^2$ \\
$k/\lambda^2$          & $k\lambda^2$          & $k\lambda^2$ \\
$k/\lambda$            & $k\lambda^2$          & $k\lambda$ \\
$k$                     & $k\lambda^2$          & $k$ \\
\bottomrule
\end{tabular}
\par\smallskip
{\small\color{graytext}Orders of the minimax word cost for uniform prediction. Round report counts up.}
\end{center}

\noindent
In particular, if $s=k^{\zeta+o(1)}$ and $k/R=(a+o(1))\log_r k$ with $0<a<\infty$, the exponents of $k$ are $\max\{2-\zeta,1+a\}$ in words and one larger in tokens. Polynomial cost requires $k/R=O(\log k)$ and this condition suffices. Increasing the feedback density can move the precision boundary while leaving the polynomial boundary fixed.

\begin{center}
\begin{tikzpicture}[x=1.82cm,y=1.17cm]
\foreach \i in {1,2,3}{\draw[gray!35] (\i,1)--(\i,4);}
\foreach \i in {2,3,4}{\draw[gray!35] (0,\i)--(3,\i);}
\draw[->,navy] (0,1)--(3.25,1) node[right]{$a$};
\draw[->,navy] (0,1)--(0,4.35);
\foreach \i in {1,2,3}{\node[below,graytext] at (\i,1) {\small \i};}
\foreach \i in {1,2,3,4}{\node[left,graytext] at (0,\i) {\small \i};}
\draw[clay,very thick] (0,2)--(1,2)--(3,4);
\draw[pine,thick,densely dashed] (0,1)--(3,4);
\node[anchor=west,text=clay,font=\small] at (.08,2.36) {one report};
\node[text=pine,anchor=west,font=\small] at (.68,1.38) {all prefixes};
\node[text=navy,anchor=west,font=\small] at (1.94,2.6) {both};
\node[rotate=90,navy,font=\small] at (-.43,2.5) {word exponent};
\end{tikzpicture}
\parbox[c]{.36\linewidth}{\small\color{graytext}
At $k/R\sim a\log_r k$, the vertical axis gives $\log_k M_*$ in the limit. For $a>1$, even observing every intermediate reward cannot improve the exponent. The curves are theoretical.}
\end{center}

\smallhead{What if every query must run to the end?}
If only the response at depth $k$ is ever observed, the word cost is at least $48\gamma^2r^k$ for advantage even with unlimited interaction. Draw independent uniform $u_i$ and compare the joint experiment to one returning only fair signs. Under the latter law each schedule is independent of the teacher, so the divergence from that law to the true one is at most $Mr^{-k}/6$ by the chain rule and the bound $-\tfrac12\log(1-g^2/4)\le g^2/6$. Under fair signs $\E g_k(X)=0$, whereas under the true law advantage requires $\E g_k(X)\ge4\gamma$. Pinsker's inequality gives the bound. The ability to stop early is essential.

\section{The cost of precision}\label{sec:precision}

We first show that even unlimited interaction cannot eliminate a quadratic cost in independent reports. A difficulty with using a mean squared error lower bound directly is that a learner can obtain a small average advantage while performing very poorly on many trials. We use a bounded vector field in the integration-by-parts argument to bound the expected product directly.

\begin{lemma}\label{lem:precision}
Advantage $\gamma>0$ requires $M\gtrsim_\gamma k^2/s$ and $B\gtrsim_\gamma k^3/s$.
\end{lemma}
\begin{proof}
Fix the first $\lfloor k/2\rfloor$ directions and reveal them. Restrict the other $m=\lceil k/2\rceil$ to a plane, writing them as $(\cos t_i,\sin t_i,0,\ldots,0)$. Use independent priors on $[-b,b]$, $b=\pi/8$, with density $b^{-1}\cos^2(\pi t/(2b))$. A single prior coordinate has Fisher information $\pi^2/b^2$.

Write $z_i=\langle u_i,x_i\rangle$ at the positions of one observation. Since $|\partial_{t_i}z_i|^2\le1-z_i^2$, the trace contribution is bounded using
\[
 \|\nabla_t g_h\|^2\le
 \sum_{i\le h}(1-z_i^2)\prod_{j\le h,\,j\ne i}z_j^2\le1 .
\]
The sum is the probability of exactly one failure among independent trials with success probabilities $z_i^2$. By \eqref{eq:law}, the trace of the Fisher information of a sign is at most $1/3$. It is zero before the unknown positions. For the score $S$ of the joint density of parameters, seed and transcript this gives
\begin{equation}\label{eq:score}
 \E\|S\|^2\le m\pi^2/b^2+\tfrac{s}3\min\{M,2B/k\}.
\end{equation}
Indeed the scores of successive responses have mean zero given the parameter and past. For each fixed seed and label path all queries on that path are fixed when differentiating the likelihood. The budget bound allows padding with dummy responses.

Project each recommended input at an unknown position onto the plane and take its unoriented line, using a default at zero. Estimate $t_i$ by a nearest point on the prior arc in the angular metric modulo $\pi$. If $\delta_i$ is the acute angular distance of the line from the true direction, then $|\widehat t_i-t_i|\le2\delta_i$ by the triangle inequality and the width of the arc. Thus, for $y=\widehat t-t$,
\[
 g_k(X)\le |g_k(X)|\le\prod_{i=1}^m\cos\delta_i
 \le e^{-\|y\|^2/8}\le a,\qquad a=(1+\|y\|^2/8)^{-1}.
\]
A zero projection gives a zero product, so the inequality still holds. In particular $\E a\ge4\gamma$.

For fixed data let $V(t)=a y$. This is a smooth version of the radial field used in Hardy's inequality. Direct differentiation gives $-\mathrm{div}_t V=(m-2)a+2a^2$ and $\|V\|^2=8a(1-a)$. Integrate by parts, as in the van Trees argument \cite{vt}, using that the prior vanishes on the boundary. For $m>2$,
\[
 (m-2)\E a\le-\E\,\mathrm{div}_t V=\E\langle V,S\rangle
 \le\sqrt{8\E a\,\E\|S\|^2}.
\]
Consequently $\E\|S\|^2\ge\gamma(m-2)^2/2$. Combining with \eqref{eq:score} proves both bounds for sufficiently large $k$. For bounded $k$, at least one length-$k$ word is necessary on some path by the final-sign symmetry.
\end{proof}

\section{How much can one batch reveal?}\label{sec:filtration}

For this lower bound give the learner all prefix reports. Use the product prior $\mu$ of independent uniform unit vectors in $\R^r$. Let $Q_i$ average a function of the teacher over all coordinates after $i$, leaving its other arguments fixed. We decompose the joint density of the teacher and transcript into signed terms depending on initial segments of directions. The terms need not correspond to possible learning histories on their own.

\begin{lemma}[Tail comparison]\label{lem:tail}
At a fixed history let $K(u,y)$ be the probability of the vector $y$ of new signs in a fixed batch. If $f$ depends on the first $i$ directions and $i\le j<k$, then
\[
 \|fK-Q_j(fK)\|_1
 \le C_r \sqrt{N_j}\,r^{-(j-i)/2}\|f\|_1,
\]
where $N_j$ counts words longer than $j$. The norm on the left integrates over $\mu$ and sums over $y$.
\end{lemma}
\begin{proof}
Replace each response at depth greater than $j$ by a fresh fair sign, producing $K'$. At a fixed teacher, the divergence from $K$ to $K'$ is bounded by the sum of $g_h^2/4$ over replaced responses, by the chi-squared bound on divergence. Fixing the first $i$ directions and averaging the rest gives $\E g_h^2\le r^{-(h-i)}$. Each word contributes at most one term per depth, hence at most a geometric sum. Pinsker and Jensen bound the mean $L^1$ distance of the kernels by the claimed factor, uniformly in the first $i$ directions. Multiply by $|f|$ and integrate. Since $Q_j(fK')=fK'$ and $Q_j$ contracts $L^1$, a factor two suffices to replace $fK'$ by $Q_j(fK)$.
\end{proof}

The fresh tail used here belongs to the reference measure in a norm calculation. The posterior after seeing real labels need not have independent coordinates.

\subsection{A potential that prices long words}

Set $\beta=1/4$ and $\alpha=r^\beta$. Charge a signed piece $f$ at level $i$ an amount $w_i\|f\|_1$. Use the weights
\[
 w_i=\alpha^i \quad\text{for words},\qquad
 w_i=\alpha^i(i!/k^i)^{2\beta R/k}\quad\text{for tokens}.
\]
In both cases $w_{i+d}\le\alpha^d w_i$, $w_0=1$ and $w_k\ge\alpha^k e^{-2\beta R}$ by $k!\ge(k/e)^k$. The weights need not increase. The factorial term discounts progress early in a sequence because early experiments are cheap.

\begin{lemma}\label{lem:step}
Let a batch cost $b$. Each incoming piece at a history can be expanded into pieces after the batch at a total charge, summed over all its outcomes, of at most the old charge times
\[
 C_r(1+b)^\beta\quad\text{for words},\qquad
 C_r\big(r^{k/(2R)}+b/k\big)^\beta\quad\text{for tokens}.
\]
\end{lemma}
\begin{proof}
For an incoming level $i$ take the first nonnegative integer $d$ satisfying
\[
  r^d\ge b\quad\text{for words},\qquad
  r^d\ge b/(i+d+1)\quad\text{for tokens},
\]
capping it at $k-i$. Expand
\[
 fK=Q_{i+d}(fK)+\sum_{j=i+d}^{k-1}(Q_{j+1}-Q_j)(fK).
\]
The first term has norm at most $\|f\|_1$. For each summand apply $Q_{j+1}$ to the residual in Lemma~\ref{lem:tail}. Since $N_j\le b$ for words or $N_j\le b/(j+1)$ for tokens, the norm is at most $C_r r^{-(j-i-d)/2}\|f\|_1$. If the cutoff was capped before the inequality held, the sum is empty. Geometric summation using $\alpha<\sqrt r$ bounds the charge by $C'_r w_{i+d}\|f\|_1$. Grouping the initial $d$ layers into one term avoids a charge for every level.

For word cost, $d>0$ implies $r^{d-1}<b$. For tokens, if $d<k/(2R)$ then $w_{i+d}/w_i\le r^{\beta k/(2R)}$. Otherwise $r^{d-1}<b/(i+d)$ and
\[
 \frac{w_{i+d}}{w_i}
 \le r^{\beta d}\left(\frac{i+d}{k}\right)^{2\beta Rd/k}
 \le (rb/k)^\beta .
\]
Here the exponent of the fraction is at least $\beta$. This cancels the length denominator even for a batch chosen on a rare history.
\end{proof}

\subsection{Composition across the tree of histories}

Fix the random seed, start at the constant density one, and pad empty batches through round $R$. Apply Lemma~\ref{lem:step} at each node of the tree of possible outcomes. Bound the multiplier for future rounds by the largest one among its children before summing their incoming charges. Induction bounds the final charge by the maximum product of batch factors along any path. The pathwise budget and the arithmetic--geometric mean inequality thus give respectively
\begin{equation}\label{eq:charge}
 C_r^R(1+M/R)^{\beta R},
 \qquad C_r^R\big(r^{k/(2R)}+B/(kR)\big)^{\beta R}.
\end{equation}
This holds after averaging over the independent seed as well.

Compare two laws on a \emph{reference} teacher, seed and transcript. In the first law the reference teacher answers the queries. In the second its last direction is reversed before answering. Both use the same prior on the reference. Since reflection preserves $\mu$, the second density is the reflection of the first. Every term of level below $k$ cancels in the difference. The total variation distance is thus at most the final charge divided by $w_k$, using the triangle inequality on the remaining signed pieces.

The bounded statistic $g_k(X)$ evaluated using the reference teacher has expectation at least $4\gamma$ in the first law and at most $-4\gamma$ in the second. Thus total variation is at least $4\gamma$. This step gives the reference to the test only after the learner has committed to $X$. Combining with \eqref{eq:charge} and taking powers $1/(\beta R)$ gives
\[
 r^{k/R}\le C_{r,\gamma}(1+M/R),\qquad
 r^{k/R}\le C_{r,\gamma}\big(r^{k/(2R)}+B/(kR)\big).
\]
For $k/R$ large enough the additive smaller terms can be absorbed. When $k/R$ is bounded, $Rr^{k/R}=O_{r,\gamma}(k)$ and $k^2/s\ge k$, so Lemma~\ref{lem:precision} suffices. This proves both converses. For $R>k$ the precision bound alone suffices for the stated capped expressions.

\section{Matching upper bound with terminal labels}\label{sec:upper}

A batch can do three things at once. It can check the reliability of the most recent estimates, improve them, and measure extensions of each base that could survive the check. We charge for all three before seeing any answers.

\subsection{From coordinate tables to directions}

For unit estimates $v_i$ write $D(v)=\sum_i\|v_i-u_i\|^2$. If $D(v)\le .01$, every subset of correlations has product at least $1-D(v)/2$. At each length the two product tensors obey
\[
 \left\|\bigotimes_{i\le h}v_i-\bigotimes_{i\le h}u_i\right\|_F^2
 =2\left(1-\prod_{i\le h}\langle v_i,u_i\rangle\right)\le D(v).
\]
Contracting with any input tensor gives error at most $.1$ in the signal and $.025$ in probability. The word of estimates itself attains probability at least $.74875$. We use the inequality
\begin{equation}\label{eq:norm}
 \|\operatorname{unit}(a u+e)-u\|\le 2\|e\|/a,\qquad a>0,\quad\|u\|=1 ,
\end{equation}
by the triangle inequality, with an arbitrary unit vector at zero.

Suppose an existing base of inputs has signal $A$ and we want to append new directions $u'_1,\dots,u'_m$. For every $1\le j\le m$, measure all $r^j$ words obtained by appending a length-$j$ coordinate suffix to that base. Average the doubled signs from $n_j$ independent copies per cell into an array $Y_j$. Its mean is $A\bigotimes_{\ell=1}^j u'_\ell$. Given the arrays, contract $Y_j$ against the estimated directions $v'_1,\ldots,v'_{j-1}$ along its first $j-1$ axes. Normalize the resulting vector to obtain $v'_j$. All these computations are performed \emph{after} the batch. Before normalization the vector is
\begin{equation}\label{eq:contract}
 A\left(\prod_{\ell<j}\langle v'_\ell,u'_\ell\rangle\right) u'_j+e_j,
 \qquad \E[\|e_j\|^2\mid Y_{<j},\text{base},u]\le 4r/n_j .
\end{equation}
The bound holds because the earlier estimates form a unit tensor independent of the next array's noise. Each new cell uses separate observations, even for coincident inputs.

\subsection{Scheduling and decoding one batch}

Set $L=\lceil k/R\rceil+1$. The state consists of a committed prefix of length $p$ and a provisional draft of $t\le L$ directions, initially both empty. Use a sufficiently large constant $C$ depending only on $r$. Round up all repeat counts.

\smallhead{Check and refine.}
For each draft position, measure the old word through that position $Ck$ times. Use these averages of doubled signs for validation. In separate queries replace just the last direction of each such prefix by each coordinate vector, again $Ck$ copies per coordinate. Normalize this vector of means to refine the position.

\smallhead{Prepare every continuation.}
For every possible discard count $0\le d\le t$, use the old committed prefix and the first $t-d$ \emph{unrefined} draft inputs as the base. Collect the tables of \eqref{eq:contract} with
\[
 m_d=\min\{L-d,k-p-t+d\},\qquad
 n_{d,j}=\left\lceil C r^{(L-d-j)/2}\right\rceil
 \quad(1\le j\le m_d).
\]
The total number of words used for all these tables is bounded by
\[
 \sum_{d=0}^t\sum_{j=1}^{m_d}r^j n_{d,j}
 \le C_r C\sum_{d=0}^t r^{L-d}\le C'_r C r^L .
\]
A rollback of size $d$ is covered by a shorter continuation. This geometric reduction matters when $L$ grows.

\smallhead{Choose a base, then decode.}
Keep the longest initial part of the draft for which every validation average is at least $.85$. Let $d$ be the number dropped. Commit the refinements at all surviving positions. Read the tables for $d$ only, forming a new draft of length $m_d$ by \eqref{eq:contract}. Its measurements used the old base, even though the next batch uses the improved one. Stop when the committed prefix and draft together reach $k$ and return the corresponding estimates. If the budget of $R$ batches expires first, return a default answer.

\subsection{Why the algorithm finishes}

We bound three types of error, uniformly in the teacher. Throughout the analysis the cost is charged for every scheduled table, including those left unread.

\smallhead{Committed positions.}
There are at most $RL\le3k$ validations. For $C$ large, conditional Hoeffding bounds and a union bound put every validation average within $.05$ of its mean with probability at least $.999$. The expected sum of squared raw vector errors in \emph{all} refinement measurements is at most $12r/C$, by conditional variance. With failure probability at most $.001$, this sum is below $.0025\cdot .8^2/4$ by Markov's inequality. On these events every commitment together has squared error at most $.0025$. Indeed, by induction the old committed prefix has alignment at least $.995$. Every retained old draft prefix has alignment at least $.80$ by validation. Thus each refinement signal multiplier, which uses the preceding old prefix, is at least $.80$. Equation~\eqref{eq:norm} and the raw error budget close the induction. The old base selected for the next tables also has alignment at least $.80$.

\smallhead{How many positions can be lost?}
The choice of $d$ depends only on history and the new validation and refinement group, independent of the new suffix noises conditional on the teacher. For the chosen draft of size $m=m_d$, let $H$ be the largest $h\le m$ with $\sum_{j\le h}\|e_j\|^2\le\eta=10^{-4}$. When the base has alignment at least $.80$, the first $H$ estimates have total squared error at most $.0025$. To see this, induct using \eqref{eq:contract}: as long as the earlier squared error is at most $.0025$, the next multiplier is at least $.75$, and $4\eta/.75^2<.0025$. Under the previous good events, these $H$ positions will pass validation in the following batch. The new committed prefix and these positions together then have squared error at most $.005$, placing their partial signals above $.99$.

The quantity $D'=m-H$ is defined from the noise even if a commitment failed. By conditional Markov and the geometric allocation, for $0\le a<m$,
\[
 \Pp(D'>a\mid\text{history, choice},u)
 \le\frac{4r}{\eta C}\sum_{j\le m-a}r^{-(L-d-j)/2}
 \le K_r C^{-1} r^{-a/2}.
\]
Thus the sum of $D'$ across generated drafts has expectation at most $K'_r R/C$. With failure probability at most $.001$ this sum is at most $R/2$. On the earlier good events the actual discards are bounded by this sum. If the method never reaches length $k$, no suffix is truncated by the horizon and the length after $R$ rounds is
\[
 RL-2\sum_{\text{rounds}}d\ \ge\ RL-R\ \ge\ k,
\]
a contradiction. An empty update also obeys this formula.

\smallhead{The final draft.}
Whether the current draft will reach $k$ is determined as soon as $d$ is chosen, before reading the selected suffix tables. For each possible first completion time the conditional probability of $D'>0$ is at most $K_r/C$. Multiply by the probability of completing first at that time and sum over times. The bound is $K_r/C$, without a factor $R$. Taking $C$ large enough makes this at most $.001$. Consequently with probability at least $.99$ the method finishes with total squared error at most $.005$.

The word count is $O_r(R(kL+r^L))=O_r(k^2+Rr^{k/R})$. Each word costs at most $k$ tokens. This proves Theorem~\ref{thm:main}. The construction has deliberately conservative constants. In Section~\ref{sec:data} we examine the cost of checking all alternatives at realistic simulation budgets.

\section{Information at a candidate word}\label{sec:score}

The remaining lower bound in Theorem~\ref{thm:dense} permits interaction after every word. Reveal the first $\lfloor k/2\rfloor$ directions and hold them fixed. Reindex the remaining $m=\lceil k/2\rceil$ positions by $1,\ldots,m$. Queries ending in the known part can be simulated with independent randomness. The number of words reaching the unknown part is at most
\[
             N=\min\{M,\lfloor 2B/k\rfloor\}.
\]
One may use just the budget under study in this expression. A lower bound on $N$ gives both word and token bounds.

As in Lemma~\ref{lem:precision}, use a product prior with $u_i=(\cos\theta_i,\sin\theta_i,0,\ldots,0)$. Each angle has density
\[
       b_0^{-1}\cos^2\!\big(\pi\theta/(2b_0)\big)
       \quad\text{on }[-b_0,b_0],\qquad b_0=\pi/8.
\]
Its Fisher information is $\pi^2/b_0^2=64$. Append the recommendation as one final candidate without reports. Pad shorter candidates with zero inputs solely for defining the following quantities on the unknown part.
\begin{equation}\label{eq:dist}
        z_i=\langle u_i,x_i\rangle,\qquad
        a_i=1-z_i^2,\qquad
        D_j=\sum_{i=1}^j a_i,\quad D_0=0 .
\end{equation}
We call $D_j$ the distortion through position $j$. The signal through that position has absolute value at most $e^{-D_j/2}$. In the rest of Sections~\ref{sec:score} and~\ref{sec:causal}, a report at $j$ refers to the original depth $\lfloor k/2\rfloor+j$.

\smallhead{Information of a sign.}
Since $|\partial_i z_i|^2\le a_i$, where $\partial_i$ denotes differentiation in $\theta_i$, we have $|\partial_i a_i|^2\le4a_i$. Write $g$ for the full signal at the report. The conditional Fisher information for coordinate $i$ is
\begin{equation}\label{eq:sign}
       \frac{(\partial_i g)^2}{4-g^2}
       \le C\,\ind_{\{i\le j\}}\,a_i e^{-D_j}.
\end{equation}
Indeed the squared product excluding position $i$ is at most $e^{1-D_j}$. The information trace is at most $1/3$, since
\[
        \|\nabla g\|^2\le
        \sum_{i\le j} a_i\prod_{\ell\le j,\,\ell\ne i}(1-a_\ell)\le1 .
\]
The last sum is the probability of exactly one failure in independent trials with failure probabilities $a_i$. We also use the pathwise bound
\begin{equation}\label{eq:distintegral}
           \sum_{i>a}a_i e^{-D_i}\le e^{-D_a}
\end{equation}
obtained by integrating $e^{-x}$ over consecutive distortion increments.

\smallhead{Information of a transcript.}
Let $S$ denote the gradient in $\theta$ of the log joint density of the prior and transcript, including the seed. Use the seed's own parameter-independent law, counting measure on discrete outcomes and Lebesgue measure on angles. At fixed seed and fixed outcome path, the learner's inputs and its output are fixed when differentiating the likelihood. Conditional scores have mean zero given the teacher and the past. Thus for deterministic weights $v_i$, $\E\sum_i v_i^2 S_i^2$ is the weighted prior information plus the expectation of the sum of the corresponding weighted conditional Fisher information terms. The same calculation applies to finite stopped experiments by padding with dummy outcomes. We will include any artificial stopping tests among the scored observations.

\begin{lemma}[Weighted accuracy on an event]\label{lem:weighted}
Suppose a transcript specifies a terminal candidate. Let $F$ be a fixed set of coordinates, $v_i\ge0$ fixed weights supported on $F$, and $\sum_i v_i\ge4\max_i v_i$. If
$\Pp(\sum_{i\in F}a_i\le A)\ge p$ at that candidate, with $A\ge1$, then
\begin{equation}\label{eq:weighted}
      \E\sum_i v_i^2 S_i^2\ \ge\
      \frac{c p}{A}\left(\sum_i v_i\right)^2 .
\end{equation}
The event need not be observable by the learner.
\end{lemma}
\begin{proof}
Project each terminal input onto the plane. Estimate $\theta_i$ by the nearest point of the prior arc to the projected unoriented line, using angular distance modulo $\pi$ and a fixed default at zero. For a nonzero projection let $\delta_i$ be the acute distance between this line and the true direction. Since the arc has width $\pi/4$, the error $y_i=\widehat\theta_i-\theta_i$ obeys $|y_i|\le 2\delta_i\le\pi\sin\delta_i$. Thus $y_i^2\le\pi^2 a_i$, also valid at zero.

Set $f=(1+\sum_{i\in F} y_i^2/(\pi^2 A))^{-1}$ and $V_i=v_i f y_i$. Holding the data fixed,
\[
 -\osc_\theta V
  = f\sum_i v_i-\frac{2f^2}{\pi^2 A}\sum_i v_i y_i^2
  \ge f\bigg(\sum_i v_i-2\max_i v_i\bigg).
\]
The prior vanishes on the boundary. Integration by parts, as in the van Trees argument~\cite{vt}, and Cauchy--Schwarz give
\[
  \tfrac12\Big(\sum_i v_i\Big)\E f
  \le \E\langle V,S\rangle
  \le \bigg(\pi^2 A\,\E f\ \E\sum_i v_i^2 S_i^2\bigg)^{1/2}.
\]
Here $f^2\sum_{i\in F} y_i^2\le\pi^2 A f$, and $\E f\ge p/2$. This proves the claim. The integration uses the unconditional joint density throughout.
\end{proof}

\section{The cost of approaching a usable prefix}\label{sec:causal}

\begin{proposition}\label{prop:causal}
Even with a report at every depth and interaction after every word, advantage requires $N\gtrsim_\gamma k\log^2(2k)$.
\end{proposition}

Consider a cut after position $h$. If a candidate aligns a long segment ending at the cut, it estimates many directions well simultaneously. Lemma~\ref{lem:weighted} lets us price this event with weights that increase near the cut. Two issues prevent us from simply stopping at the first aligned word. The stopping decision depends on the unknown teacher, and long words may provide information at many different cuts. We first construct a smooth random test whose information cost we can pay. We then use a family of stopped runs to control how many cuts can benefit from a single word.

It suffices to consider large $k$ and $N\le k^3$. Recall $\lambda=\log(2k)$. Throughout this section set
\[
                 T=12,\qquad L=50\lambda,\qquad q=\lceil50\lambda\rceil .
\]

\subsection{Accounting for the stopping decisions}

For a sum $d$ of a fixed subset of the current distortions $a_i$, consider a Bernoulli test with probability of stopping
\begin{equation}\label{eq:gate}
 \rho_H(d)=\cos^{2q}\!\left(\frac{\pi}{2}
       \left[\frac{d-H}{H}\right]_{0}^{1}\right),
 \qquad H\in\{T,L\},
\end{equation}
where $[\,\cdot\,]_0^1$ denotes clipping to $[0,1]$. It stops surely for $d\le H$ and never for $d\ge 2H$. The analyst applies the test to the proposed word before the learner receives any reports. If it stops, the terminal candidate is that word. Otherwise the learner continues unchanged. These tests serve only to analyze the original experiment. The learner never sees the test outcomes or the unknown parameters.

\begin{lemma}[Information of the tests]\label{lem:gates}
In any run using at most $2k$ such tests per candidate, each with a fresh coin and stopping at the first positive outcome, the total expected contribution of the tests to the information trace is $O(\lambda^2)$.
\end{lemma}
\begin{proof}
For a single test write $\rho=\rho_H(d)$. In the transition region put $t=\pi(d-H)/(2H)$. The inequality $1-\cos^{2q} t\ge\sin^2 t$ gives
\[
       \frac{(\rho'_H(d))^2}{\rho(1-\rho)}
       \le \frac{\pi^2 q^2}{H^2}\rho^{1-1/q}.
\]
In that region $\|\nabla d\|^2\le 4d\le8H$. With $\epsilon=(2k)^{-20}$, we have
$\rho^{1-1/q}\le e^{20\lambda/q}(\rho+\epsilon)$ by considering $\rho\ge\epsilon$ and $\rho<\epsilon$ separately. The conditional trace is therefore bounded by
\begin{equation}\label{eq:gateinfo}
                    C q^2(\rho+\epsilon).
\end{equation}
At deterministic points the score of the observed outcome is zero. Both outcome probabilities are continuously differentiable with zero derivative at their zeros. This justifies the likelihood differentiation and integration by parts in Section~\ref{sec:score}, including at the edges of the transition region. The transcript records the binary outcomes only. The probability law integrates out the auxiliary uniforms used to generate them.

The expected sum of the conditional stop probabilities over tests actually attempted equals the expected number of positive outcomes, at most one. The additive part in~\eqref{eq:gateinfo} contributes at most $Cq^2\epsilon\,2k(N+1)$. Combining these estimates proves the lemma.
\end{proof}

\subsection{Coupled runs on nested intervals}

The root interval is $(0,m]$. For an interval $I=(a,b]$ of size $n=b-a>\lambda^{16}$, put $w=\lfloor\sqrt n\rfloor$. Form disjoint children $J=(h,h+w]$ with
\[
          h=a+\lceil n/2\rceil+jw,\qquad j=0,1,\ldots,\quad h+w\le b .
\]
The total length $U$ of the children is at least $n/3$ for large $k$. Stop subdividing when $n\le\lambda^{16}$. For large $k$, the root is internal and each leaf has size at least $\lambda^8/2$. All nodes at the same level have the same size. The large cutoff exponent merely makes the accumulated error terms negligible.

The root run is the original experiment. To define a child's run, insert two tests at every candidate, including the final recommendation, \emph{before} all tests inherited from the parent.
\begin{enumerate}
\item Test $D_h-D_a$ with threshold $T$. Denote by $G_J$ the event that this test stops the run.
\item If still running, test $D_{h+w}$ with threshold $L$.
\end{enumerate}
If neither test stops, perform the inherited tests in their original order. If none stops, accept the final recommendation or take the genuine reports on the current word, as appropriate. A run contains at most two tests per nonroot level per candidate. Couple all runs with the same teacher, seed, genuine reports and inherited coins until they separate. In particular, at a parent's last candidate, a child that has reached it still has the opportunity to perform its own two tests.

For a node $I=(a,b]$ define
\[
 P_I=\Pp\{D_b\le2L\text{ at its terminal candidate}\},\qquad
 W_I=\E\sum_{\text{words receiving genuine reports in }I} e^{-D_a}.
\]
The notation $P_I$ refers to a run indexed by an interval, distinct from the response probability $P_h(x)$ in~\eqref{eq:law}. At the root, $W_{\rm root}\le N$ and $P_{\rm root}\ge4\gamma-e^{-L}$ by the signal bound.

\begin{lemma}[Two consequences of nesting]\label{lem:nesting}
For every internal node $I$,
\begin{align}
       P_I &\le \Pp(G_J)+P_J &&\text{for every child }J,\label{eq:inherit}\\
       \sum_{J\text{ child of }I} W_J&\le e^{-T}W_I+kN e^{-L}.\label{eq:discount}
\end{align}
\end{lemma}
\begin{proof}
On a parent success, an earlier stop by the child's first test gives $G_J$. A stop by its second test already gives $D_{h+w}\le2L$. If the child reaches the parent's last candidate, then $D_{h+w}\le D_b\le2L$. This proves~\eqref{eq:inherit}.

A word reaching genuine reports in the child also reaches them in the parent. It satisfies
\begin{equation}\label{eq:pass}
               D_h>D_a+T,\qquad D_{h+w}>L .
\end{equation}
For a fixed parent word, at most one disjoint child has $D_h\le L<D_{h+w}$. Its discount is bounded by $e^{-T}e^{-D_a}$. All other children receiving reports have $D_h>L$, so each has discount at most $e^{-L}$. Sum over words and take expectations.
\end{proof}

The different thresholds have separate roles. The relative test ensures a fixed contraction in~\eqref{eq:discount} regardless of the distortion already present at $a$. The absolute test limits how many children can still use low-distortion measurements.

\subsection{How many cuts can use one word?}

\begin{lemma}[Harmonic weights]\label{lem:harmonic}
For every internal node $I$ with child width $w$,
\begin{equation}\label{eq:weightedcost}
 (\log n)^2\sum_J w\,\Pp(G_J)
 \le C\left(W_I+\frac{n}{w}+\frac{n\lambda^2}{w^2}+k^7 e^{-L}\right).
\end{equation}
\end{lemma}
\begin{proof}
Use the child's stopped transcript in Lemma~\ref{lem:weighted} with
\[
      F=(a,h],\qquad v_{i,J}=\frac{\ind_{\{a<i\le h\}}}{\max(w,h-i+w)} .
\]
On the support these weights equal $1/(h-i+w)$. Their sum is at least $\log(1+(h-a)/w)\ge c\log n$, their maximum is at most $1/w$ and the sum of their squares is at most $C/w$. On $G_J$ the final distortion on $F$ is at most $2T$. Thus, writing $S^J$ for the child's score,
\[
          c(\log n)^2\Pp(G_J)\le
               \E\sum_i v_{i,J}^2(S_i^J)^2 .
\]
Multiply by $w$ and sum over children. Before multiplication the prior costs $O(1/w)$ per child and all artificial tests together cost $O(\lambda^2/w^2)$ by Lemma~\ref{lem:gates}. These give the second and third terms of~\eqref{eq:weightedcost}.

It remains to bound the genuine reports. By score orthogonality we are summing conditional informations. We can compare these pathwise in the coupling of runs. Terms from depths with $D_j>L$ contribute at most $C k^7 e^{-L}$ by~\eqref{eq:sign}. This crude bound allows $k^3$ words, $k$ children, $k$ depths, $k$ coordinates and the outside multiplier $w\le k$.

Fix any parent word receiving reports and put
\[
                   t=\max\{0\le j\le m:D_j\le L\}.
\]
Only children with $h+w>t$ can receive reports from this word, by~\eqref{eq:pass}. For each $a<i\le t$,
\begin{equation}\label{eq:harmonicsum}
 \sum_{J:\ h\ge i,\ h+w>t}\frac{w}{(h-i+w)^2}
      \le \frac{2}{t-i+1}.
\end{equation}
Indeed the first denominator before squaring is at least $d_*=\max(w,t-i+1)$, and successive denominators are separated by at least $w$. The series is bounded by $w/d_*^2+1/d_*$ by integral comparison.

Coordinate $i$ can appear in at most $t-i+1$ reports at depths $j\le t$ on this word. Each contributes at most $C a_i e^{-D_i}$ by~\eqref{eq:sign}. Multiplication by~\eqref{eq:harmonicsum} cancels the report count. Summing over $i>a$ costs at most $C e^{-D_a}$ by~\eqref{eq:distintegral}. Summing over parent words and taking expectations gives the term $C W_I$. No independence of sibling runs is needed.
\end{proof}

\subsection{Closing the recursion}

\begin{proof}[Proof of Proposition~\ref{prop:causal}]
First bound the probability of success at a leaf $I=(a,b]$. Apply Lemma~\ref{lem:weighted} with unit weights on $I$ and $A=2L$. The prior and tests contribute $O(n+\lambda^2)$. Every word reaching genuine reports at this nonroot node satisfies $D_b>L$ by its second test. Depths beyond $b$ therefore cost at most $C k^2 e^{-L}$ per word. For depths in $I$, the total information about coordinates in $I$ is at most $C n e^{-D_a}$ per word by~\eqref{eq:sign} and~\eqref{eq:distintegral}. Earlier reports contribute zero. Consequently
\begin{equation}\label{eq:leaf}
         P_I\le C L\left(\frac{W_I}{n}+\frac1n+
                     \frac{\lambda^2}{n^2}+\frac{k^5 e^{-L}}{n^2}\right).
\end{equation}

Put $Q_I=W_I/(n\log^2 n)$. Denote the uniform averages of $P_J,Q_J$ over children of $I$ by $\overline P_I,\overline Q_I$. At an internal node, average~\eqref{eq:inherit}, use~\eqref{eq:weightedcost} and divide by $U\log^2 n$. The result, together with~\eqref{eq:discount}, is
\begin{align}
      P_I &\le C Q_I+\overline P_I+O(\lambda^{-7}),\label{eq:iterateP}\\
      \overline Q_I &\le \sigma Q_I+O(k^{-30}),
                 \qquad \sigma=30e^{-T}<1/64. \label{eq:iterateQ}
\end{align}
Indeed $U\ge n/3$, $w\ge\lambda^8/2$ and $\log w\ge(\log n)/3$. The coefficient in the second line is at most $e^{-T}n\log^2 n/(U\log^2 w)$. At the leaves,~\eqref{eq:leaf} and $\lambda^8/2\le n\le\lambda^{16}$ give
\[
           P_I\le C\lambda\log^2\lambda\, Q_I+O(\lambda^{-7}) .
\]

Let $\ell$ be the common leaf depth. Since $\tfrac12\log n-\log 2\le\log w\le\tfrac12\log n$,
\[
  \log_2\!\left(\frac{\log m}{16\log\lambda+2}\right)
          \le \ell=O(\log\lambda).
\]
At depth $d$, the mean of $Q_I$ is at most $\sigma^d Q_{\rm root}+O(k^{-30})$ by~\eqref{eq:iterateQ}. Iterate~\eqref{eq:iterateP} and use the leaf bound to obtain
\[
 P_{\rm root}
 \le \left(\frac{C}{1-\sigma}
            +C\lambda\log^2\lambda\,\sigma^\ell\right)Q_{\rm root}+o(1).
\]
The second coefficient tends to zero since $\sigma^\ell\le((16\log\lambda+2)/\log m)^6$. The root probability is at least $4\gamma-o(1)$, so $N\ge W_{\rm root}\gtrsim_\gamma m\log^2 m$. This proves the proposition.
\end{proof}

\section{A learner attaining the three terms}\label{sec:multiscale}

The learner keeps a committed prefix and a provisional draft. It checks the draft, improves any positions that pass, and extends the word, all in one batch. Since the learner has to order the extension measurements before seeing the checks, it pays for every possible retained length. This part of the strategy follows Section~\ref{sec:upper}. The change is how to control the total error of the committed directions without spending order $k$ words per direction.

\smallhead{Accuracy criterion.}
For a sequence of unit estimates $v$ write $\Dcal(v)=\sum_i\|v_i-u_i\|^2$ over its positions. If $\Dcal(v)\le .01$, each correlation is positive and every subproduct is at least $1-\Dcal(v)/2$. For any prefix of a completed estimate,
\[
   \left\|\bigotimes_{i\le h}v_i-\bigotimes_{i\le h}u_i\right\|_F^2
      =2\left(1-\prod_{i\le h}\langle v_i,u_i\rangle\right)\le\Dcal(v).
\]
The tensor of any allowed inputs has Frobenius norm at most one. Substitution of $v$ in~\eqref{eq:law} therefore gives uniform error at most $.025$, and the word of estimates has probability at least $.74875$. We often normalize a raw vector $z$ to $\unit(z)$, choosing an arbitrary fixed unit vector at zero. The triangle inequality gives
\begin{equation}\label{eq:normnew}
       \|\unit(a u+e)-u\|\le 2\|e\|/a
       \qquad (a>0,\ \|u\|=1).
\end{equation}

\subsection{Revising a prefix while its length changes}

Set $H=\lceil k/\Rcap\rceil+1$. Initially the committed length $p$ and draft length $t$ are zero. Each batch increases $p$ by an amount in $[0,H]$, and $0\le t\le H$. Each new commitment stores an original unit estimate with target squared error at most $c_0/H$. Here $c_0$ is a sufficiently small absolute constant. We also keep separate estimates for aligned intervals of positions. These intervals are defined using the position numbers, independently of which earlier batches committed them.

Use widths $w=H\,2^j$, $j=0,1,\ldots$, with endpoints $e$ that are positive multiples of $w$. In the first batch starting with $p\ge e+w$, revise all directions of $(e-w,e]$ in parallel with the other work. This revision, called a refresh, uses only the committed estimates available at the start of the batch. It becomes available at the end of the batch. The target total squared error for the interval is
\begin{equation}\label{eq:eta}
                   \eta_w=c_0\left(\lambda^{-1}+\sqrt{w/k}\right).
\end{equation}
Each interval is refreshed at most once. At any current committed length $p$, including after the final update, all intervals with $e+w\le p-H$ have been refreshed. Indeed the previous batch started with at least $p-H$ commitments.

\begin{lemma}[A cover at every committed length]\label{lem:cover}
If all available estimates meet their targets, the learner can assemble the committed prefix with total squared error at most $.0025$, at every update.
\end{lemma}
\begin{proof}
Start with a dyadic root of width $H$ times a power of two covering $(0,k]$. Drop nodes disjoint from $(0,p]$. Accept any contained node whose refresh is available. Split any other intersecting node into halves, except that at width $H$ use the original individual commitments for the remaining positions.

At width $w$ an intersecting node needing further work either straddles the cut at $p$ or ends at $e>p-w-H$. There are at most four such nodes, since $w\ge H$ and endpoints are spaced by $w$. At most eight refreshed intervals are therefore used at each scale, and at most $4H$ original commitments are used in total. There are $O(\lambda)$ relevant scales and $\sum_{w\le k}\sqrt{w/k}=O(1)$ over these widths. The sum of the budgets in~\eqref{eq:eta} and the original errors is bounded by a constant times $c_0$. Choose $c_0$ sufficiently small.
\end{proof}

\subsection{Measurements made in one batch}\label{sec:batch}

Let $v_1,\ldots,v_p$ be the assembled committed prefix and $v_{p+1},\ldots,v_{p+t}$ the old draft. Use a sufficiently large constant $C_r$ and round all repeat counts up. All groups of measurements below use fresh independent reports, even for coincident inputs. Apart from the refreshes, one terminal report per word suffices.

\smallhead{Check the draft and improve its directions.}
For $i=p+1,\ldots,p+t$, measure the old word through $i$ with $C_r H\lambda$ repeats. Average the doubled signs to obtain a validation value. In separate words replace only the last vector by each of the $r$ coordinate vectors and use $C_r H\lambda$ repeats per coordinate. The vector of means, after normalization, is the proposed original commitment for position $i$. Its raw mean is $u_i$ multiplied by the product through $i-1$ in the old word.

\smallhead{Prepare all extensions.}
For every possible number $0\le d\le t$ of dropped draft positions use as base the old inputs through $p+t-d$, before any improvement. Define
\begin{equation}\label{eq:table}
      m_d=\min(H-d,k-p-t+d),\qquad
      n_{d,j}=\big\lceil C_r r^{(H-d-j)/2}\big\rceil
      \quad(1\le j\le m_d).
\end{equation}
For each $j$, append all $r^j$ coordinate suffixes of length $j$ to the base, with $n_{d,j}$ copies per suffix. Form the array $Y_{d,j}$ of average doubled signs. If the base has true product $A$ and $u'_1,\ldots,u'_{m_d}$ are the subsequent true directions, the mean array is $A\bigotimes_{\ell\le j}u'_\ell$.

\smallhead{Refresh all due intervals.}
In every due interval of width $w$, set $b_w=\min(s,w)$. For each position $i$ in that interval and each coordinate vector, follow the assembled committed prefix except for replacing position $i$ by that vector. End the word at $i+b_w-1$ and request a report at every depth from $i$ to that endpoint. These inputs are available since at least $w$ committed positions follow the interval. Use
\begin{equation}\label{eq:refresh}
               n_w=\left\lceil\frac{C_r(w+\lambda)}{b_w\eta_w}\right\rceil
\end{equation}
copies per coordinate. For each coordinate average the doubled signs over copies and depths. The resulting raw vector has conditional mean
\begin{equation}\label{eq:mult}
       u_i\cdot\frac1{b_w}\sum_{h=i}^{i+b_w-1}
               \prod_{\ell\le h,\,\ell\ne i}\langle u_\ell,v_\ell\rangle .
\end{equation}
The products may vary across depths. Their average is common to all coordinate variants. Normalize each vector and store the interval.

\smallhead{Update after receiving the reports.}
Keep the longest initial part of the draft with every validation at least $.85$. Let $d$ be the number dropped, commit the improved estimates for the surviving positions, and set $p'=p+t-d$. Use only the extension arrays for this $d$. In increasing order of $j$, contract $Y_{d,j}$ along its first $j-1$ axes against the already decoded new directions $v'_1,\ldots,v'_{j-1}$. Normalize the resulting vector to obtain $v'_j$. Before normalization it has the form
\begin{equation}\label{eq:contractnew}
   A\left(\prod_{\ell<j}\langle v'_\ell,u'_\ell\rangle\right)u'_j+e_j,
   \qquad
   \E[\|e_j\|^2\mid\text{past},d,Y_{d,<j},u]\le \frac{4r}{n_{d,j}} .
\end{equation}
The contraction uses a unit tensor independent of the current array's noise. The choice of $d$ precedes inspection of the extension arrays. Each entry of the current array has variance at most $4/n_{d,j}$.

The new state has committed length $p'$ and draft length $m_d$. If their sum is $k$, assemble the updated committed cover and append the new draft to return the answer. Otherwise repeat up to $\Rcap$ batches. On failure to finish, return a default answer.

\subsection{Accuracy of the commitments}

First bound the noise of every measurement used to construct a committed cover. These bounds concern errors around conditional means, even on a history with inaccurate estimates. By conditional Hoeffding bounds and a union bound over at most $\Rcap H\le3k$ checked positions, with probability at least $.999$ every validation is within $.05$ of its true mean and every raw improvement vector has squared noise at most $.80^2c_0/(4H)$. This uses $C_r H\lambda$ copies per coordinate.

For a due interval stack the $rw$ raw noise coordinates of its refresh in a vector $E$. For every fixed unit $z\in\R^{rw}$, conditional independence and Hoeffding give
\[
   \Pp\{|\langle z,E\rangle|\ge t\mid\text{past},u\}
           \le 2\exp(-c\,n_w b_w t^2).
\]
A Euclidean $1/2$-net of the unit sphere has size at most $5^{rw}$ by packing disjoint balls of radius $1/4$ inside a ball of radius $5/4$. Its maximum absolute projection bounds $\|E\|/2$ from above. Consequently
\[
   \Pp\{\|E\|^2>\eta_w/16\mid\text{past},u\}
      \le 2\cdot5^{rw}\exp(-c\,n_w b_w\eta_w/64)
      \le (2k)^{-12}
\]
for sufficiently large $C_r$. There are at most $2k$ possible refreshes, each requested at most once. Summing the conditional failure bounds at their scheduled times gives total failure probability below $.001$. This whole-interval estimate avoids a separate high-confidence requirement at each coordinate.

On the joint event, induct on the batches. The old committed cover has squared error at most $.0025$ by Lemma~\ref{lem:cover}. Every retained old draft prefix has true product at least $.80$, by validation. Hence the preceding product for each retained improvement is at least $.80$, and~\eqref{eq:normnew} gives its target squared error $c_0/H$. Each refresh multiplier in~\eqref{eq:mult} is above $.99$. Normalization multiplies the sum of squared errors by at most $4/.99^2$, so every refresh meets~\eqref{eq:eta}. This closes the induction. The base for the chosen extension likewise has product at least $.80$.

\subsection{Progress and the last draft}

We give the discard argument of Section~\ref{sec:upper} to account for variable-length progress. The new point is that a saved part of a draft will still validate after changing the committed cover.

For each chosen draft of size $m_d$, let $h_*$ be the largest $h\le m_d$ for which $\sum_{j\le h}\|e_j\|^2\le\delta$, where $\delta=10^{-4}$, and put $Z=m_d-h_*$. Define this noise statistic also when prior commitments have failed. If $A\ge .80$, the first $h_*$ decoded directions have total squared error at most $.0025$. Indeed, as long as the preceding error is at most $.0025$, the next multiplier in~\eqref{eq:contractnew} is at least $.75$. The bound $4\delta/.75^2<.0025$ closes the induction. These directions and the next committed cover together have total squared error at most $.005$ on the commitment event. Their true prefix signals exceed $.99$, so all $h_*$ pass the following checks.

Conditional on history, teacher and the choice of $d$, Markov's inequality and~\eqref{eq:contractnew} imply for integers $0\le a<m_d$,
\[
      \Pp(Z>a\mid\text{past},d,u)
      \le\frac{4r}{C_r\delta}\sum_{j\le m_d-a}r^{-(H-d-j)/2}
      \le \frac{K_r}{C_r} r^{-a/2}.
\]
Here and below $K_r$ is independent of the design constant $C_r$. Empty drafts have $Z=0$. Summing the expectations over all generated drafts gives at most $K'_r\Rcap/C_r$. With probability at least $.999$ the sum of $Z$ is at most $\Rcap/2$. On the commitment event, actual discards are bounded by this sum. If the learner never finishes, the horizon never truncates an extension, and the total length after $\Rcap$ rounds is
\[
               \Rcap H-2\sum d\ \ge\ \Rcap H-\Rcap\ \ge\ k ,
\]
a contradiction. The factor two accounts for discarding a position and shortening the next extension by one.

Whether a draft first reaches the horizon is determined before reading its extension arrays. Conditional on that decision and history, the probability $Z>0$ is at most $K_r/C_r$. Multiplying by the probability of first finishing at each possible batch and summing costs only $K_r/C_r$ in total. Choose $C_r$ to make this at most $.001$. The noise bounds used here never condition on future successful validations. Taking a union bound with the preceding events gives probability above $.99$ of completion with total error at most $.005$.

\subsection{Worst-case cost}

The extension arrays in one batch, including every unread alternative, cost at most
\[
       \sum_{d=0}^{t}\sum_{j=1}^{m_d} r^j n_{d,j}
          \le K_r C_r\sum_{d=0}^{t} r^{H-d}
          \le K'_r C_r r^H .
\]
Thus their total is $O_r(\Rcap r^{k/\Rcap})$. Checks and improvements cost $O_r(kH\lambda)$ in all. For $H\le\lambda$ this fits $O_r(k\lambda^2)$. For $H>\lambda$, we have $kH\lambda\le \Rcap H^3=O_r(\Rcap r^H)$.

At each width at most $k$ positions are refreshed. By~\eqref{eq:refresh}, the refresh cost divided by $k$ is bounded up to a constant by
\begin{equation}\label{eq:refreshcost}
    \sum_{w\le k}\left[
       1+(1+\lambda/w)(1+w/s)\min\{\lambda,\sqrt{k/w}\}
           \right]=O(\lambda^2+k/s),
\end{equation}
where $w$ runs over $H,2H,4H,\ldots$. There are $O(\lambda)$ widths. The constant and $\lambda/w$ terms inside the expanded product contribute $O(\lambda^2)$ by $\sum_w1/w=O(1)$. The $w/s$ term contributes $O(k/s)$ by $\sum_w\sqrt{kw}=O(k)$. The cross term contributes at most $O(\lambda^3/s)=O(k/s)$.

This proves the upper bound in Theorem~\ref{thm:dense}, including the token bound since no word costs more than $k$ tokens. Combining Lemma~\ref{lem:precision}, Proposition~\ref{prop:causal} and the round bound in Section~\ref{sec:filtration} proves the corresponding lower bound. The maximum of the three costs is within a factor of three of their sum.

\section{What changes with a coarse initial sequence?}\label{sec:warm}

The hint in~\eqref{eq:hint} can have large error on individual directions. Its useful property is a lower bound on all subproducts. For $c_i=\langle v_i,u_i\rangle$ we have $\sum_i(1-c_i)\le .9$, so each $c_i\ge .1$ and $\prod_{i\in F} c_i\ge1-\sum_{i\in F}(1-c_i)\ge .1$ for every subset $F$. The learner can use later positions for replication immediately. Near the end of a word fewer depths remain, so the optimal order requires more copies for those positions.

\begin{proof}[Proof of Theorem~\ref{thm:warm}]
\smallhead{One-batch design.}
Put
\[
        b_i=\min(s,k-i+1),\qquad
        S_*=\sum_{i=1}^k b_i^{-1/2},\qquad
        n_i=\lceil C_r S_*/\sqrt{b_i}\rceil .
\]
For each coordinate variant of position $i$, use the hinted inputs elsewhere and take $n_i$ words through depth $i+b_i-1$. Take all $b_i$ reports from depth $i$ onward. The vector of averaged doubled signs has mean as in~\eqref{eq:mult} with $b_i$ in place of $b_w$, now with multiplier at least $.1$. The expected sum of squared raw errors is at most
\[
                  4r\sum_i\frac1{b_i n_i}\le 4r/C_r.
\]
Apply~\eqref{eq:normnew} and Markov's inequality. For sufficiently large $C_r$ the normalized total squared error is at most $.01$ with probability at least $.99$. This suffices for prediction. As $S_*\le2\sqrt{s}+k/\sqrt{s}$, the number of words is at most $r(k+C_r S_*^2)=O_r(k^2/s)$.

\smallhead{A local family of teachers.}
Take $v_i=e_1$ everywhere. Fix and reveal the first $\lfloor k/2\rfloor$ true directions equal to $e_1$. At the last $m=\lceil k/2\rceil$ positions, reindexed by $1,\ldots,m$, use independent uniform signs $\sigma_i$ and
\[
           u_i=(\cos\theta,\sigma_i\sin\theta,0,\ldots,0),
           \qquad \theta=1.25/\sqrt m .
\]
The total hint error is at most $m\theta^2=1.5625$. Use the learner's predictor to maximize $\widehat P_k$ over the $2^m$ words consisting of the teacher directions in this family. On prediction success, the selected word has probability at least $.75-.05=.70$. A word with $D$ erroneous signs has signal $\cos(2\theta)^D$. For large enough $m$ this is at most $\exp(-2\theta^2 D)$, below $.8$ when $D\ge m/8$. Thus the sign decoder has expected Hamming loss below $.135m$.

\smallhead{Testing one sign at a time.}
Let $\sigma^{(i)}$ flip bit $i$ and let $\mathcal L_\sigma$ denote the transcript law, including the seed. For a fixed word use $z_i=\langle u_i,x_i\rangle$ in the unknown coordinates. Decomposing $x_i$ along $u_i$ and its orthogonal complement gives $|x_{i,2}|\le\sin\theta+\sqrt{1-z_i^2}$. For a report reaching the first $j$ unknown coordinates write $g(\sigma)$ for its signal. Then
\begin{align*}
 \sum_i\big(g(\sigma)-g(\sigma^{(i)})\big)^2
 &\le 4\sin^2\theta\sum_{i\le j}x_{i,2}^2
                      \prod_{\ell\le j,\,\ell\ne i}z_\ell^2\\
 &\le 8\sin^2\theta\left(m\sin^2\theta+
        \sum_{i\le j}(1-z_i^2)\prod_{\ell\le j,\,\ell\ne i}z_\ell^2\right)
 \le C/m .
\end{align*}
The sum in the parentheses is at most one by the single-failure argument. Binary probabilities stay in $[.25,.75]$, hence relative entropy is at most a constant times squared signal difference. The likelihood chain rule compares the same word at the same observed history under both hypotheses. Summing the comparison over $i$, then taking expectation over histories under $\sigma$, gives
\[
          \sum_i\kl(\mathcal L_\sigma\Vert\mathcal L_{\sigma^{(i)}})
                  \le C N s/m ,
\]
where $N$ counts the budget of words reaching the unknown part as in Section~\ref{sec:score}.

Average the two-point testing inequality over adjacent vertices of the sign cube. For any decoder, its mean number of sign errors is at least
\[
 \frac12\sum_{i=1}^m
    \left(1-\E_\sigma\TV(\mathcal L_\sigma,\mathcal L_{\sigma^{(i)}})\right)
       \ge \frac m2\left(1-\sqrt{C N s/m^2}\right)
\]
by Pinsker and Jensen. This is the usual Assouad argument. Comparison with $.135m$ gives $N\gtrsim m^2/s$. For bounded $k$ one may use two teachers equal to the hint $e_1$ except at the last position, where the directions are at angles $\pm\pi/3$. Both meet~\eqref{eq:hint}, and their length-$k$ probabilities differ by more than $.05$ on the word ending in $e_2$ with earlier inputs $e_1$. Thus some path must query the last position.
\end{proof}

\section{Other transition matrices and dependent reports}\label{sec:variants}

\subsection{A matrix state with arbitrary unknown rotations}

Fix integers $q\ge1$ and $r\ge2q$. A token is now an $r\times q$ matrix $X$ with operator norm at most one. The hidden parameter at time $i$ is a $q\times r$ matrix $F_i$ with orthonormal rows. Thus $F_i=W_i U_i^\top$ allows arbitrary orthogonal $W_i$ and $r\times q$ orthonormal frames $U_i$. For a known unit $e\in\R^q$, define
\[
 z_0=e,\qquad z_i=F_i X_i z_{i-1},\qquad g_i=e^\top z_i .
\]
Keep the sign law, token charges and batch constraints of Section~\ref{sec:setup}. A distinct known initial vector can be absorbed in the first control. No pair of operators is assumed to commute. For example the controls include $F_i^\top O$ for every orthogonal $O$, though the learner does not know these controls initially.

\begin{theorem}[Matrix controls]\label{thm:matrix}
Let $a=r/q\ge2$ and $1\le R\le k$. With one terminal sign per word the minimax costs for recommendation and advantage are
\[
 M_*\asymp_{r,q,\gamma} k^2+Ra^{k/R},\qquad B_*\asymp_{r,q,\gamma} k(k^2+Ra^{k/R}).
\]
With $s$ independent reports the same lower bounds hold with $k^2$ replaced by $k^2/s$. Uniform prediction over all matrix controls imposes a separate requirement.
\end{theorem}

\begin{proof}
\smallhead{Propagation.}
Take independent Haar row frames. Given the first $i$ frames and a fixed sequence, $\E F_j^\top F_j=(q/r)I$ for $j>i$ gives $\E\|z_h\|^2\le a^{-(h-i)}$ for $h>i$. Reflection of the last frame negates the terminal signal. Lemmas~\ref{lem:tail} and~\ref{lem:step} and the proof of \eqref{eq:charge} apply with $r$ replaced by $a$, including the factorial token weight. This proves the round term when $k/R$ is large.

More generally the same proof works with independent hidden parameters, contractive transitions, a unit start and unit linear readout, whenever $\E\|T_i(X)v\|^2\le\rho\|v\|^2$ at fixed $X,v$ with $0<\rho<1$ and the terminal readout is centered over the last parameter at fixed input and state. Use $a=1/\rho$. In place of reflection integrate the terminal signal of the recommended word against the final signed pieces. Each level below $k$ contributes zero by centering, so the final charge is at least $4\gamma w_k$. For bounded $k/R$ reveal the first $\lfloor k/2\rfloor$ parameters. Short queries can now be simulated. On the remaining $m$ steps use word weights and allow a decision after every informative word. The initial state of the suffix can depend on its known prefix, with norm at most one. Each one-word update multiplies the charge by at most a fixed $C_\rho>1$, so $C_\rho^N\ge4\gamma a^{m/4}$. Here $N$ bounds words reaching the suffix and each costs at least $k/2$. For bounded $k$ at least one word reaching the last step is necessary by centering. This gives both round terms.

\smallhead{Precision.}
Use the prior of Lemma~\ref{lem:precision} on the last $m$ angles, now setting $F_i=(\cos t_i I_q,\sin t_i I_q,0)$. Write $\dot z_i=\partial_{t_i}z_i$ with the data fixed. Orthogonality of the two rotated row frames gives
\[
 \|\dot z_i\|^2+\|z_i\|^2\le\|z_{i-1}\|^2,\qquad \partial_{t_i}^2z_i=-z_i.
\]
The downstream product contracts. Thus $\sum_i |\partial_{t_i}g_h|^2\le1$ by telescoping, so \eqref{eq:score} holds. In the recommended sequence take the smooth field $V_i=\partial_{t_i}\|z_i\|^2$ on the unknown coordinates. Then
\[
 \|V\|^2\le4,\qquad -\operatorname{div}V=2\sum_i(\|z_i\|^2-\|\dot z_i\|^2)\ge 2m g_k^2-2.
\]
Integration by parts gives $2(\E\|S\|^2)^{1/2}\ge 2m(4\gamma)^2-2$. Combining with \eqref{eq:score} proves the precision terms.

\smallhead{A scalar path and a matrix experiment.}
Put $u_i=F_i^\top e$. Rank-one controls $X_i=x_i e^\top$ recover the scalar product exactly. We use these controls for recommendation, validation and refinement. Searching only on this path would retain $r$ as the exponential base. To reduce it, replace the continuation arrays of Section~\ref{sec:upper}. Fix a base with terminal signal $A$ and reindex the following $m_d$ positions locally.

For position $j$, run $j-1$ independent, uniformly random $r\times q$ isometries $H_1,\ldots,H_{j-1}$ before the probe. Use $H_1ee^\top$ instead of $H_1$ to reset the base. Starting at $e$ write $w_t=F_tH_t w_{t-1}$, so the actual incoming state is $Aw_{j-1}$ for $j>1$. After the data arrive use the previously decoded row frames to form $\widehat w_t=\widehat F_t H_t\widehat w_{t-1}$ from the same isometries. Let $w_0=\widehat w_0=e$. Conditional on those frame estimates, which come from separate observations, rotational invariance gives
\[
 \E\|\widehat w_l\|^2=a^{-l},\quad
 \E\langle w_l,\widehat w_l\rangle
 =a^{-l}\prod_{t\le l}\frac{\langle F_t,\widehat F_t\rangle_F}{q}.
\]
Indeed $\E H_t v w^\top H_t^\top=\langle v,w\rangle I_r/r$ by invariance and trace.

For each input index $b\le r$ and state index $c\le q$, use the token $e_b e_c^\top$ at $j$, where coordinate vectors have the dimensions of their slots. If $j=1$, compose this token on the right with $ee^\top$ to implement the same reset. Measure its terminal sign. In separate words, if $j<m_d$, append the additional token $e_f e_g^\top$ for every $f\le r,g\le q$ and measure the new terminal sign. Multiply the doubled observation in each experiment by $a^{j-1}\widehat w_{j-1,c}$ and sum the averages over $c$. The resulting vector and tensor have conditional means
\[
 D_j u_j,\quad D_j(F_j\otimes u_{j+1}),\qquad
 D_j=A\prod_{t<j}\langle F_t,\widehat F_t\rangle_F/q .
\]
The entry indexed by $(g,b,f)$ in the second array uses the additional token above. All actions are fixed before observing any answer. Use independent isometries and noise for each repetition and each index, and disjoint records for different $j$.

For each index take $N_j=\lceil C a^{j-1}a^{(L-d-j)/2}\rceil$ repetitions, with $L,d$ as in Section~\ref{sec:upper}. By the second moment identity, the conditional expected sum of squared errors of both arrays is at most $C_{r,q} a^{j-1}/N_j$. Summing all repetitions and rollback choices costs $O_{r,q}(C a^L)$ words per batch by two geometric series. The extra token never passes the proposed continuation's end.

\smallhead{Decoding.}
When $D_j\ge.7$, normalize the vector to estimate $u_j$. For $j<m_d$, contract the measured tensor in its first two indices with $e$ and this estimate of $u_j$. Normalize to estimate $u_{j+1}$ provisionally, contract the original tensor in its last index with this provisional vector, and take a nearest row frame. If the joint raw error norm is $b_j$, the direction and row-frame errors are bounded by $C_{r,q} b_j$. Indeed \eqref{eq:norm} bounds the first error by $2b_j/.7$. For small enough $b_j$ the next contraction has true multiplier $D_j\langle u_j,\widehat u_j\rangle\ge.6$ with additive error at most $b_j$, and the last has multiplier at least $.5$ by the same argument. Projection onto row frames after positive rescaling at most doubles distance to the target. The closest row frame is unchanged as a set by positive rescaling. For larger $b_j$ use bounded diameters. Only the estimate from the first vector is used in the recommended scalar path. The provisional estimate is local to the matrix calculation.

If $A\ge.80$ and $\sum_{j\le h} b_j^2$ is sufficiently small, all multipliers through $h$ exceed $.7$ and the directional squared error through $h$ is at most $.0025$. This follows by induction using $\langle F,\widehat F\rangle_F/q=1-\|F-\widehat F\|_F^2/(2q)$. Markov and geometric summation give the same discard tail $O_{r,q}(C^{-1}a^{-b/2})$ for more than $b$ lost positions. The validation, completion and first-finishing-draft arguments of Section~\ref{sec:upper} apply unchanged to the scalar path. Validation and improvement cost $O_{r,q}(k^2)$ words, while continuation costs $O_{r,q}(Ra^{k/R})$.
\end{proof}

\subsection{When correlated signs can be separated}

\begin{proposition}[Dependent additive errors]\label{prop:shared}
In the scalar experiment let a fresh random vector $Z$ be drawn for each word, independently of the teacher, queries and other words. It has known law, centered entries and $|Z_h|\le b<1/2$. Given this vector the signs are independent with means $g_h/2+Z_h$. Then the orders in Theorem~\ref{thm:dense} still apply, with constants allowed to depend on $b$.
\end{proposition}
\begin{proof}
Set $\delta_0=1$ and draw independent fair signs $\delta_h$ for the other positions. Send $\delta_{i-1}\delta_i x_i$ in place of $x_i$. Decode report $h$ as $\delta_hY_h$, then discard the flips. Even conditional on $Z$, independent averaging over the flips gives the product law with means $g_h/2$. This exactly implements the original experiment at identical cost.

Conversely, start with independent signs of means $g_h/[2(1-b)]$. For $b>0$ sample $Z$ and, independently across depths, retain each sign with probability $1-b$, otherwise returning a sign of conditional mean $Z_h/b$. This gives the stated dependent law. At $b=0$ use the identity. For the stronger independent signs the probabilities are bounded away from zero and one by a constant depending on $b$. All divergence and information upper bounds in Sections~\ref{sec:precision}, \ref{sec:filtration}, \ref{sec:score} and \ref{sec:causal} then change only by constant factors. The stopping tests, which are separate analytical devices, are unchanged. The original target probabilities and recommendation criterion are used throughout.
\end{proof}

For example, let $Z_h$ be the same fair sign times $1/4$ at all depths. Distinct signs have conditional covariance $1/16$ for every teacher and word. Their Fisher information can grow linearly with $s$ despite this floor. Take even $s$, a planar first direction $(\cos t,\sin t)$, first input $e_2$, and later factors giving alternating prefix products $(-1)^{h-1}\sin t$. The alternating sum of reports has mean derivative $s/2$ at zero and variance $15s/16$. Score Cauchy--Schwarz gives information at least $4s/15$. A bounded two-state Markov nuisance with slow correlation decay is also covered. A covariance floor alone cannot justify replacing $s$ by its reciprocal.

\section{What happens with a finite budget?}\label{sec:data}

The proof suggests that paying for alternative continuations can make a learner more robust. We tested this implication. We then asked a separate question motivated by the outcome. Can the learner improve a fixed schedule without taking an extra round? The two tests have different teachers, independent noise and separate recorded plans.

\smallhead{Evaluation.}
Teachers have independent uniform planar directions. We simulate independent signs exactly by binomial counts at repeated words. The evaluator computes $P_k(X)$ analytically after the learner commits to a word. We report the fraction of teachers above $.70$, the mean probability and its lower decile. In this section a success is one trial meeting the threshold. It is a prior average and does not certify the worst-case guarantee. A separate sufficient test for uniform accuracy checks $D(v)\le.01$ using the teacher after training.

\smallhead{First test.}
Write $h=k/R$. For $k\in\{24,48,96\}$, $h\in\{3,6,8\}$ and multipliers $c\in\{16,64,256\}$ we allowed $c(kh+2^h)$ words per batch, using 512 teachers per setting. The designated comparison had $k=96$, $h=6$, $c=64$. All three methods used geometric repeats for new tables, rounded down after fitting them to the remaining cap. The plain method took fixed jumps without refinement. The refit method spent half of each subsequent batch refining the preceding block. Revision used $L=h+1$, budgeted half of each subsequent nonempty-draft batch for checking and refinement, and assigned four repeats per coordinate for each validation repeat. Missing inputs at termination were filled with the first coordinate. Every planned branch was charged, even when its unused independent noise was skipped in simulation.

\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
First test & Hits / 512 & Mean $P_k$ & Decile & Words & Tokens ($10^6$)\\
\midrule
Plain   & 0 & .5768 & .5000 & 654,304 & 32.35\\
Refit   &357& .7019 & .6821 & 654,754 & 30.24\\
Revision& 0 & .5000 & .5000 & 651,119 & 15.69\\
\bottomrule
\end{tabular}
\end{center}

The prespecified prediction of a five-point advantage over refit failed. Revision discarded 35.3 positions on average and left positions uncovered in every primary trial. With the same word ceiling its actual tokens were much lower because it repeatedly measured short prefixes. The asymptotic analysis controls expected discarded length with a large constant. This scaled-down implementation did not reach that regime.

\smallhead{Second test.}
We retained fixed jumps and tested two changes. Write $Y_j$ for the newly acquired arrays, with $n_j$ repeats per cell. The first change, joint fitting, initializes with successive contractions and runs two reverse--forward pairs of coordinate updates on unit vectors to minimize
\[
 \sum_{j=1}^h n_j\left\|Y_j-\bigotimes_{i\le j} v'_i\right\|_F^2.
\]
Each update normalizes a sum of contractions over all arrays containing that coordinate. The model in this objective ignores a common unknown base multiplier. For a fixed positive multiplier, all tensor norms are one, so the coordinate minimizers are unchanged. This is a coupled rank-one fit in the spirit of \cite{coupled}. The second change, angular probing, replaces the Cartesian refinement probes by the current estimate and its perpendicular, splitting repetitions approximately $20{:}80$. It directs more measurements toward angular error. Earlier inputs remain the old estimates throughout the batch. Both changes use only information available at scheduling time or offline processing after the batch.

A fresh experiment used $k=96$, $h\in\{3,6,8\}$ and multipliers $32,64,128,256$. Methods shared the 512 teachers per cell and had independent label noise. The primary cell again had $h=6$ and multiplier 64. Each method used exactly 654,754 words and 30,242,038 tokens there.

\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Fresh test & Hits / 512 & Rate & Mean $P_k$ & Decile & Paired gain (SE)\\
\midrule
Refit & 345 & .674 & .7021 & .6837 & ---\\
Joint fitting & 458 & .895 & .7118 & .6997 & .221 (.024)\\
Angular probing &437& .854 & .7119 & .6947 & .180 (.026)\\
Both &499& .975 & .7211 & .7077 & .301 (.022)\\
\bottomrule
\end{tabular}
\end{center}

The combined change gained 163 hits and lost nine. An approximate 95\% paired normal interval for the rate difference is $[.258,.344]$. The mean reward probability increased by $.0190$. The large rate difference depends on the location of the threshold, and none of these 2,048 fits passed the sufficient uniform test. There was no general dominance. For $h=8$ and multiplier 128, joint fitting alone had 487 hits versus 486 for both. At $h=3$ and multiplier 128 all four succeeded on every trial.

\subsection{How much is allocation worth?}

To challenge the second result we kept its primary caps, screened schedules on 128 teachers, re-ranked five per family on 512 others and tested the selections on 4,096 separate teachers. The grid varied the fraction spent on old directions in ordinary and final batches and the decay of repeats with suffix depth. A second family varied final jumps while preserving the total length and rounds. A third pooled earlier Cartesian estimates with new ones, using per-coordinate counts as weights. Only the first comparison below the original rows changes the refit's allocation alone on the same block structure. Tuning costs across training teachers are separate from the per-teacher costs below.

\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Method & $\ge .70$ & $\ge .72$ & Mean $P_k$ & Words & Tokens ($10^6$)\\
\midrule
Original refit & .669 & .060 & .7015 & 654,754 & 30.24\\
Original combined & .958 & .670 & .7211 & 654,754 & 30.24\\
\midrule
Tuned refit & .837 & .151 & .7063 & 653,856 & 30.06\\
Unequal jumps & .910 & .206 & .7065 & 653,830 & 30.13\\
Pooled refit & .909 & .260 & .7119 & 653,928 & 30.11\\
Tuned combined & .992 & .869 & .7260 & 654,028 & 29.99\\
\bottomrule
\end{tabular}
\end{center}

The designated comparison, original combined minus tuned refit at $.70$, was $.120$ (paired 95\% interval $[.107,.133]$). Against the refit ending in jumps of seven and five the difference fell to $.048$. A subsequent exploratory test paired pooling with unequal jumps and used 2,048 further teachers after separate selection. This stronger control attained $.947$ at the threshold, versus $.958$ for original combined, a difference of $.0112$ (SE $.0065$). Its mean $P_k$ was $.7128$, versus $.7210$. The tuned combined method scored $.990$ and $.7260$, respectively. The stronger control therefore explains much of the first threshold gain. No algorithm in these tests enjoys a demonstrated general practical advantage.

In a final exploratory comparison, 2,048 new teachers shared the same unequal schedule across all methods, with 653,830 words and 30,127,782 tokens each. Pooled refit scored $.946$ and combined scored $.992$ at $.70$. The difference was $.0459$ (paired 95\% interval $[.0354,.0564]$), with a mean probability gain of $.0141$. At $.72$ the same methods scored $.442$ and $.920$. Intervals are conditional on the selected schedules, with no adjustment across descriptive comparisons.

The scripts reproduce all trials, including the failures. They use NumPy binomial sampling and separate random streams, with master seeds 822163, 882163 and 352971. Checks cover integer charges, deferred versus explicit simulation of unused branches, agreement of joint sweeps with direct contractions, and reproduction of the original design in the tuning code. All experiments concern the specified input and noise law.

\subsection{Which changes improve a fixed schedule?}\label{sec:ab}

\smallhead{The price of discarded positions.}
In an ordinary untruncated batch with $L=t=7$, the sum of the geometric cell weights over all alternatives is
$\sum_{d=0}^7\sum_{j=1}^{7-d}2^j2^{(7-d-j)/2}=746.985$.
The original integer allocation leaves 27 repeats per cell at depth seven on the no-discard branch. This explains a source of noise. It does not establish an exact failure law for every fixed schedule. For instance, with an unrevised sequence of blocks, a single fixed block with minimum repeat level $n$ and geometric allocation has conditional probability at most $C_r e^{-c_r n}$ of an error above a fixed tolerance, given an adequately aligned base. Indeed reserve an error budget proportional to $r^{-(h-j)/4}$ for the squared noise at step $j$. Conditional Hoeffding on each unit contraction gives a tail at most $C_r\exp(-c_r n r^{(h-j)/4})$. Summing these tails proves the bound, with the induction in Section~\ref{sec:upper} converting small noises into a good block. A union bound over $R$ opportunities thus explains a sufficient $\log(2R)$ repeat factor to control such local failures. It yields neither an independent product of failure probabilities nor a minimax lower bound for learners that can later repair a block.

\smallhead{Two modifications.}
The first modifies decoding at no cost. The dot product of each raw refinement vector with its old direction estimates the old prefix product through that position. Use its sign to orient the next refinement vector and the last sign to orient all new tables. The first refinement uses the assumed positive base. The signs estimate whole prefixes, so no further multiplication of these signs is required.

The second uses two slices for every suffix table after the first batch. At the final old position, replace the draft direction by either itself or its perpendicular. Allocate each cell's repeats approximately $80{:}20$ across these choices, keeping totals unchanged. Let $c$ be the true direction in that basis, $\widehat c$ its normalized estimate from independent refinement measurements and $n_i,Y_i$ the counts and observed cell means of the two slices. Use the weighted estimate
\[
 \frac{\sum_i n_i\widehat c_iY_i}{\sum_i n_i\widehat c_i^2}.
\]
For a base through the penultimate old input of signal $A$, its conditional mean is the desired suffix entry times $A(\sum n_i\widehat c_i c_i)/(\sum n_i\widehat c_i^2)$. A noisy estimated direction therefore introduces an unknown factor. In particular the estimator is generally biased, and unequal Bernoulli variances preclude a blanket optimality claim. With sign correction we also orient by the estimated sign through the penultimate input. Both slices are read. This is a fixed-jump design that can repair the last input, without the full rollback guarantee.

\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Method & Hits / 1,024 & Mean $P_k$ & Decile & Hits, tuned & Mean, tuned\\
\midrule
Refit & 697 & .7023 & .6848 & 830 & .7012\\
Refit, two slices & 538 & .6930 & .6661 & 578 & .6666\\
Combined & 984 & .7213 & .7089 & 1,010 & .7261\\
Combined, signs & 980 & .7208 & .7083 & 1,016 & .7260\\
Combined, two slices & 938 & .7176 & .7030 & 1,002 & .7236\\
Combined, signs and slices & 937 & .7180 & .7030 & 996 & .7231\\
\bottomrule
\end{tabular}
\end{center}

All arms shared 1,024 fresh teachers at $k=96$, $R=16$, with independent sign streams. The first three columns use exactly 654,754 words and 30,242,038 tokens. The last two apply the previously selected combined schedule to every method at 654,028 words and 29,985,164 tokens. On these teachers the original revision rule again had zero hits, spending fewer tokens on average. Two slices with combined fitting achieved $.916$ success. Relative to plain refit the gain was $.235$ (paired SE $.017$), but relative to combined alone it lost $.045$ (approximate paired 95\% interval for the change $[-.065,-.025]$). The tuned difference was $-.008$ (SE $.006$).

For a low-repeat test we used $R=48$, extensions of two positions with 16 and 12 repeats per cell, and 256 repeats per old Cartesian axis or its angular equivalent. Every arm used 51,968 words and 2,472,704 tokens. None of eight arms hit $.70$ on any of 1,024 teachers. Mean probability and lower decile both rounded to $.5000$ in all arms. The sign rule cannot restore a vanished signal. Other allocations of the refinement budget may yield different outcomes.

\subsection{Changing local dimension and report density}

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{grid.pdf}
\caption{First tested word budget with screening mean at least $.70$. The open point missed this threshold on fresh teachers. Panel A uses fixed jumps with a preceding-block refit. Panel B uses interval refreshes. Cost measures words, with token and label counts recorded separately. The curves describe the specified learners.}
\label{fig:grid}
\end{figure}

For each setting we screened scales $C=4,8,\ldots,512$ in powers of two on 48 shared spherical teachers. We tested the first qualifying scale on 192 independent teachers without reselection. New suffix tables at depth $j$ used $\lceil C(r-1)r^{(h-j)/2}\rceil$ repeats per cell. In panel A each old coordinate received $C(r-1)k$ repeats. For panel B, after $m$ blocks, refresh the last $w=h\,2^{v_2(m)}$ positions, where $v_2$ counts powers of two dividing $m$. At position $i$ take $b_i=\min(s,mh-i+1)$ reports beginning there, on $\lceil C(r-1)\sqrt{kw}/b_i\rceil$ words per coordinate. Estimate a direction by normalizing the coordinate averages over all these reports. Every action in a batch uses the old estimates. These finite schedules test the measurement principle separately from the conservative worst-case construction.

At $k=24$, jump eight required $.413$, $6.04$ and $75.50$ million words on the selected grid for dimensions two, three and four. The held-out mean at dimension two, jump six was $.6978$ (SE $.0042$). The other 30 settings, including the two fixed-refit controls, met the threshold in held-out mean. At $k=96$ increasing $s$ from one to 96 changed the selected interval-refresh budget from $1.209$ to $.599$ million words for 32 batches, and from $15.959$ to $14.396$ million for eight batches. The two-report budget at 32 batches actually increased because a higher scale was selected. No refresh in these designs can use more than 48 reports. The terminal-only preceding-block controls selected $2.358$ and $16.182$ million words, respectively. The empirical reductions do not track a universal $1/s$ law.

\section{What is specific to this result?}

\smallhead{Parallel search.}
Gerbner and Keszegh \cite{tree} analyze how far one can follow a hidden path with simultaneous vertex queries. Br\^anzei, Paparas and Recker \cite{rounds} obtain a dependence of the form $R n^{1/R}$ in ordered search. Substitution of $n=r^k$ already gives the round term in our answer. Checking an estimate and backing up after a noisy mistake has a long history \cite{noisy}. Rollback also appears in speculative decoding \cite{spec}. The exponent and the idea of checking a provisional answer both have clear precedents.

\smallhead{Reinforcement learning.}
Barnea, Levy and Mansour \cite{barnea} give a horizon-over-phases exponent for cooperative reward-free exploration. Their hard two-state example reveals whether the action prefix has survived. Related restrictions on batches appear in \cite{zhang,johnson}. Kausik et al.\ \cite{kausik} study partially observed rewards including a noisy correct-prefix example. With coordinate teachers and coordinate inputs our product reduces to an indicator of a correct prefix. Allowing all real inputs changes the converse. A query can have weak nonzero dependence on every unknown direction without passing a single discrete test.

For contrast, let an exact oracle reveal the longest matching prefix of a uniformly random key of length $k$ on $r$ symbols. Grant the learner all newly matched symbols across a batch and one additional symbol when available. Given the past, the remaining tail stays uniform because the symbol at the first mismatch is also exposed. For $b$ queries, the probability of matching $j$ additional symbols is at most $\min\{1,br^{-j}\}$. If $D$ is the total increment including the extra symbol, a geometric sum gives $\E r^{D/2}\le C_r\sqrt{1+b}$. The pathwise budget argument of Section~\ref{sec:filtration} now yields the same round obstruction for identification with high probability when $k/R$ is large. In the noisy real model this disclosure rule would fail to simulate the labels. Signed averaging replaces the exact unexplored suffix, and the factorial weights charge separately for reaching late positions.

\smallhead{Tensor learning.}
Rank-one bandits \cite{katariya}, polynomial bandit optimization \cite{huang}, active approximation of tensor networks \cite{hab} and spectral learning of recurrent systems \cite{rnn} address neighboring problems. Here the tensor order varies during training, the factors are nested, and each trial supplies only bounded noisy observations. These features drive the precision lower bound, the design of continuations and the use of later measurements for refining earlier directions.

\smallhead{Where this model ends.}
Intermediate reports can be useful in reasoning tasks \cite{lightman}. Our reports are fresh signals with exactly specified conditional means. They differ from human judgments of intermediate validity and from correlated values generated by a common verifier. The argument makes no prediction about how faithfully such signals can be obtained from text. Proposition~\ref{prop:shared} covers an additive disturbance with a specific conditional law. The results do not extend automatically to human supervision.

\section{Open questions}

The scalar report-count problem is resolved under the stated law. For matrix controls, the remaining questions include uniform prediction and the sharp dense-report dependence. The Haar construction uses many different real-valued experiments in a single batch. Its finite constants and the performance of discretized alternatives are open. On the original scalar problem, can an algorithm with the worst-case guarantee beat a tuned fixed schedule at comparable budgets? The failure in Section~\ref{sec:ab} keeps this question open. Finally, how much can feedback density help for a verifier whose hidden state depends on the inputs and persists across words?

\smallhead{Acknowledgment.}
A private technical review suggested interval-level concentration, the matrix family, a latent-noise experiment, sign correction and nested probes. The present analysis supplies the matrix estimator and tests both the statistical and finite-budget limitations of these suggestions.

\end{document}